\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Integral witnesses in imaginary quadratic orders},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Integral witnesses in imaginary quadratic orders}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study existential definitions after inverting a finite set of rational primes in an imaginary quadratic field.
A choice of Pell discriminant excludes new integral solutions with poles, and a height estimate separates the digits of a tuple.
Three witnesses define simultaneous rationality, and five define simultaneous membership in the integers.
Combining this descent with a five-variable integer representation gives seven witnesses for any computably enumerable set.
All positive instances at integer inputs have ordinary integer witnesses, so the same equation works over every intermediate ring.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Davis, Putnam, Robinson and Matiyasevich~\cite{DPR,Mat}
proved that every computably enumerable set has a Diophantine
representation over \(\Z\). Sun and Xie~\cite{SX} give the
small-variable input to the integer construction used here.
Poonen~\cite{Poonen03} and Eisentr\"ager, Everest and
Shlapentokh~\cite{EES} study the role of allowed denominators.
We want one equation to work even if a subring omits the
inverses used in the ambient localisation. For this purpose
we arrange that every positive integer instance has
ordinary integer witnesses.

\begin{definition}
For a set \(S\) of rational primes and an imaginary quadratic
field \(K\) write \(R_S:=\Z[S^{-1}]\) and
\(A_S(K):=\mathcal O_K[S^{-1}]\). A polynomial defines a
set with \(k\) witnesses if membership is equivalent to
the existence of a zero in its remaining \(k\) variables.
Write \(T_j(A)+D_j(A)\sqrt\Delta:=(A+\sqrt\Delta)^j\)
for \(\Delta=A^2-1\) and \(A\ge2\).
\end{definition}

\begin{restated}{th:fields72}
Let \(K\) be imaginary quadratic and \(S\) a finite nonempty
set of rational primes. Use \(R_S=\Z[S^{-1}]\) and
\(A_S(K)=\mathcal O_K[S^{-1}]\). The following constructions
give integer polynomials.
\begin{enumerate}
\item For each \(m\ge1\) three witnesses simultaneously
define \(R_S^m\) over \(A_S(K)\).
\item Five witnesses simultaneously define \(\Z^m\)
over every unital subring \(R\subseteq A_S(K)\).
\item For every computably enumerable set \(D\subseteq\mathbb N\)
one can effectively construct \(F(e,\mathbf x)\) such that
for every \(e\in\mathbb N\) and every such subring \(R\),
\[
           e\in D\quad\Longleftrightarrow\quad
             \exists\mathbf x\in R^7\quad F(e,\mathbf x)=0 .
\]
\end{enumerate}
All the witnesses at every solution in the indicated domains
belong to \(R_S\), and the first four in the last part belong
to \(\Z\). At ordinary integer inputs, whenever witnesses
exist one can take them all in \(\Z\).
For fixed \(S\) the same polynomials work simultaneously for
all imaginary quadratic fields unramified at \(S\).
\end{restated}

Take \(K=\Q(i)\), \(S=\{5\}\) and \(A=11\). Then
\(v_5(A^2-1)=v_5(120)=1\) in both completions at five.
A pole of \(y\) would force \(x^2=1+120y^2\)
to have negative odd valuation.
The integral bound on the reduced ordinate is
\(2/\sqrt{20}<1\). Figure~\ref{fig:im72} describes the
two uses of the resulting Pell pairs.

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=3.1em,row sep=1.8em]
 {Y,\ Yb} \arrow[r,"{\text{Pell equations}}"] &
 {Y,\ Yb\in\Z} \arrow[d,"{Y\ne0}"]\\
 {z_1,\ldots,z_m\in R_S} & {b\in\Q}
 \arrow[l,"{\text{height bound}}"]
\end{tikzcd}
\caption{Two integral ordinates give a rational quotient.
The size of the modulus then separates the input coordinates.}
\label{fig:im72}
\end{figure}

This note uses the earlier elimination theorems from
\cite{Full56}. We recall the polynomial for the two square
roots to make the change of sign transparent. Use \(h_0\)
for absolute logarithmic height and \(\mu_S\) for the
normalised sum of logarithms of local absolute values at
the infinite places and at primes over \(S\). On nonzero
\(S\)-integers the latter is nonnegative by the product
formula. Each place has weight its local degree divided
by the number field degree.

\section[Localised imaginary quadratic orders]{Integral witnesses after inverting primes in imaginary quadratic orders}
\label{sec:fields72}

The real argument in Section~394 of~\cite{Full56} needed an
inverted prime that supports an infinite group of rational
points on a circle. In an imaginary quadratic field an ordinary
Pell equation can still give only rational integer pairs even
when the ambient ring permits denominators. This yields
integer witnesses over arbitrary intermediate rings.

\begin{theorem}\label{th:fields72}
Let \(K\) be imaginary quadratic and \(S\) a finite nonempty
set of rational primes. Use \(R_S=\Z[S^{-1}]\) and
\(A_S(K)=\mathcal O_K[S^{-1}]\). The following constructions
give integer polynomials.
\begin{enumerate}
\item For each \(m\ge1\) three witnesses simultaneously
define \(R_S^m\) over \(A_S(K)\).
\item Five witnesses simultaneously define \(\Z^m\)
over every unital subring \(R\subseteq A_S(K)\).
\item For every computably enumerable set \(D\subseteq\mathbb N\)
one can effectively construct \(F(e,\mathbf x)\) such that
for every \(e\in\mathbb N\) and every such subring \(R\),
\[
           e\in D\quad\Longleftrightarrow\quad
             \exists\mathbf x\in R^7\quad F(e,\mathbf x)=0 .
\]
\end{enumerate}
All the witnesses at every solution in the indicated domains
belong to \(R_S\), and the first four in the last part belong
to \(\Z\). At ordinary integer inputs, whenever witnesses
exist one can take them all in \(\Z\).
For fixed \(S\) the same polynomials work simultaneously for
all imaginary quadratic fields unramified at \(S\).
\end{theorem}

We count witnesses over localisations. Theorem~61.1 of~\cite{Full56}
already gives the smaller count of six on imaginary quadratic
orders without inverted primes.

\begin{lemma}\label{lem:localpell72}
One can choose a rational integer \(A\ge10\) such that for
\(\Delta=A^2-1\) the solutions of
\[
                 x^2-\Delta y^2=1,\qquad x,y\in A_S(K)
\]
are precisely \(\pm(T_j(A),D_j(A))\) for \(j\in\Z\).
If the primes of \(S\) are unramified in \(K\), the choice
can be independent of \(K\).
\end{lemma}
\begin{proof}
At each unramified odd \(p\in S\) impose \(A\equiv1+p\bmod p^2\).
Then the local order of \(\Delta\) is one at every prime over
\(p\), ruling out a pole of \(y\) by parity. At ramified odd
\(p\in S\) choose \(A\) with \(A^2-1\) a nonsquare unit
modulo \(p\). Such residues exist since the number of pairs
\(a^2-b^2=1\) over \(\mathbb F_p\) is \(p-1\), by factoring.
A pole would make \((x/y)^2\) reduce to this nonsquare in
the unchanged residue field. Thus both coordinates are
integral at all odd primes.

When \(2\in S\), choose \(A\equiv2\) or \(0\bmod4\), so
that \(\Delta\equiv3\) or \(7\bmod8\), respectively.
These two units generate distinct ramified quadratic extensions
of \(\Q_2\) by adjoining their square roots. Indeed the two
classes are distinct modulo squares and neither gives the
unramified extension, generated by a square root of five.
Select a class which remains nonsquare in each completion of
\(K\) at two. Either choice works for unramified two.
For a valuation \(v\) there with \(v(2)=1\), if \(v(y)<-1\)
then \((x/y)^2=\Delta+y^{-2}\) would force \(\Delta\)
to be a square by Hensel's lemma. Thus \(2x,2y\in\mathcal O_K\).
All choices of \(A\) are simultaneous by the Chinese remainder
theorem.

Write \(\lambda=A+\sqrt{\Delta}\). In one complex embedding
multiply \(x+y\sqrt{\Delta}\) by a power of \(\lambda\)
to give modulus in \([\lambda^{-1/2},\lambda^{1/2}]\).
The new pair \(x',y'\) still has integral doubles.
As in Lemma~61.2 of~\cite{Full56},
\[
      |2y'|\le\frac{2}{\sqrt\lambda-1/\sqrt\lambda}
                  =\frac{2}{\sqrt{2A-2}}<1 .
\]
The imaginary quadratic norm forces \(y'=0\), proving
the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:fields72}]
We give the height construction because a single polynomial
with positive coefficients need not grow in complex directions.
Put \(P=\prod_{p\in S}p\) and
\[
                f(z)=(1+Pz^4)(1+(1+P)Pz^4).
\]
At any place over \(p\in S\), the nonconstant terms have
order congruent to the ramification index \(1\) or \(2\)
modulo four, for nonzero \(z\). Both factors are nonzero
and each has absolute value at least
\(p^{-1}\max(1,|z|_p)^4\), normalising \(|p|_p=p^{-1}\).
At the complex place at least one factor has modulus at least
\(\tfrac14\max(1,|z|)^4\). Indeed the difference of the
factors has modulus \(P^2|z|^4\), and subtracting \(1+P\)
times the first from the second gives \(-P\).
Retain the larger factor. Its contribution to \(\mu_S\)
is at least \(4h_0(z)-\log(4P)\) by the product formula.
The other factor has nonnegative contribution, being integral
outside \(S\). Thus for any tuple of length \(m\) and a fixed
prime \(q>4(4P)^m\) outside \(S\),
\[
        M=q\prod_{i=1}^m f(z_i),\qquad
        \mu_S(M)>\log4+4\sum_i h_0(z_i).
\]
Here \(h_0,\mu_S\) are the normalised heights and masses of
Section~388 of~\cite{Full56}.

We allow the additional requirement \(w/d\in A_S(K)\)
for \(w\) in this ring and nonzero \(d\in\Z\).
Choose \(c_1,c_2>1\) relatively prime to one another and
to \(d\), each divisible by a prime outside \(S\). Write \(P_S=\prod_{p\in S}p\) for finite \(S\) and set
\[
                G(X)=(1+c_1X)(1+c_2X).
\]
For finite \(S\) the choices
\(c_1=1+(P_S d)^2,\ c_2=1+(P_S d c_1)^2\)
are polynomial in \(d\).
With three unknowns \(V,X,r\) form
\[
 \begin{aligned}
 Y&=M V,&H&=Y^2,\\
 b&=1+2\sum_{i=1}^{m} z_iH^i-2XH^{m+1},&
 U&=4(1-DY^2),\\
 W&=1-DY^2b^2,& S_0&=d^2 Y,\\
 T_0&=d^2G(X+w/d),&
 Z_0&=S_0(r-\mathcal L w)-T_0 ,
 \end{aligned}
\]
where \(\mathcal L\) is an integral translation in the
localised ring. Use the single equation
\begin{equation}\label{eq:circle71}
       Z_0^4-2(U+W)S_0^2Z_0^2+(U-W)^2S_0^4=0.
\end{equation}
Use the certificate \eqref{eq:circle71} with this \(M\)
and with \(D\) in that formula replaced by \(-\Delta\).
Keep \(G,c_1,c_2\) of Section~394 of~\cite{Full56}.
Thus \(Y=MV\), \(H=Y^2\),
\[
 b=1+2\sum_{i=1}^m z_iH^i-2XH^{m+1},\qquad
 U=4(1+\Delta Y^2),\qquad W=1+\Delta Y^2b^2 .
\]
Again \(Y=0\) is impossible by the choice of the linear
factors in \(G\), and \(U-W\equiv3\bmod q\) separates the
two recovered square roots. Put \(u:=Z_0/S_0\). The monic quartic in \(u\)
makes \(u\) integral outside \(S\). It is nonzero since
\(U-W\ne0\). Thus \(G(X+w/d)/Y\) is integral there.
At a pole of \(w/d\) outside \(S\), both \(c_i\) are units,
so each linear factor of \(G\) has a pole, a contradiction.
The two expressions
\((u+(U-W)/u)/2\) and \((u-(U-W)/u)/2\) have squares
\(U,W\). Dividing the first by two gives a square root of
\(1+\Delta Y^2\). Both required roots are integral outside
\(S\) since their squares are. This recovers Pell pairs with
ordinates \(Y,Yb\). Lemma~\ref{lem:localpell72} makes both pairs
rational integral, so \(b\) is rational. Subtracting the
complex conjugate digit formula gives
\[
 \sum_i(z_i-\overline z_i)H^{i-1}=(X-\overline X)H^m .
\]
As \(\mu_S(H)\ge2\mu_S(M)\), the height comparison of
Section~394 of~\cite{Full56} successively forces each difference
to vanish. Then \(X\) too is rational. With rational digits
and rational \(M,w,\mathcal L\), the remaining \(V,r\)
are rational as well.

For the converse one chooses an ordinary Pell ordinate
\(Y=D_n(A)\) divisible by \(2\) and by \(M\) in \(R_S\),
using a power of the invertible Pell matrix modulo an integer
multiple of their numerator ideals. The quotient
\(D_{nj}(A)/Y\) for odd \(j>0\) permutes the odd classes
modulo powers of \(Y\) as in Lemma~19.2 of~\cite{Full56}.
Equivalently use the difference identity and binomial
calculation of Section~394 of~\cite{Full56} with \(-\Delta\)
in place of \(D\). Hence one can prescribe the same class
modulo \(Y^{2m+4}\) used there to obtain \(X,V,r\).
At integer data one chooses a multiple of \(2M\) in
\(\Z\) and performs the congruences in \(\Z\), giving
integer witnesses. Taking \(d=1\) and \(w=\mathcal L=0\)
proves the first assertion.

For the two eliminations of Section~394 of~\cite{Full56},
omit the monic root from the product for \(M\), include
the integer parameters and raise the product including
\(q\) to a sufficiently large fixed power, as there.
In the translation replace the real-place construction
by
\[
           \mathcal L=\left(q'\prod_i f(x_i)\right)^a
\]
with \(q'\) chosen by the same rule for the length of the
tuple of all remaining variables and arguments except \(r\).
Then \(h_0(\mathcal L)\ge\mu_S(\mathcal L)>
a(\log4+4\sum_i h_0(x_i))\). This dominates the required
projective height. Thus the common-root separation proof
applies unchanged and recovers a root over \(K\).
After the descent \(M\) is rational, then \(V\) is rational
and so are \(\mathcal L,r\).
Apply this first to the ternary form of Lemma~21.2 of~\cite{Full56}
and then to the padded five-variable equation of
Theorem~315.3 of~\cite{Full56}, retaining two and four coordinates
respectively as in Section~394 of~\cite{Full56}. The source
witnesses at positive integer instances may all be taken
integral in both applications. The translation at those
choices also has integral coefficients and value. The upper
ring therefore proves necessity for all subrings, and
ordinary integer witnesses prove sufficiency.
\end{proof}

\begin{corollary}\label{cor:infinite72}
Take \(A=10\), so \(\Delta=99\). For each \(m\ge1\), one
integer polynomial with three witnesses defines \(R_S^m\)
over \(A_S(K)\) for every imaginary quadratic \(K\) and
every subset \(S\) of the primes \(p\nmid99\) at which
\(99\) remains nonsquare in every completion of \(K\) above
\(p\). In particular \(S\) can be infinite and can contain
two if it meets this local condition. For each \(K\) the full
set of allowed primes has relative density \(1/4\).
\end{corollary}
\begin{proof}
At an allowed odd prime the residue of \(99\) is a nonsquare
in each residue field, since a square root there would lift
by Hensel's lemma. This applies also at ramified odd primes.
Thus the nonsquare unit argument of Lemma~\ref{lem:localpell72}
excludes poles. At two its dyadic argument gives integral
doubles. The complex estimate in that lemma now recovers the
ordinary integral Pell pairs without any finiteness assumption
on \(S\).

For a height bound independent of \(S\), set
\[
    f_j(z)=(z-j)^2-99\quad(j=0,1),\qquad
    f(z)=f_0(z)^2 f_1(z)^2 .
\]
Neither quadratic has a zero in \(K\). At an inverted
place \(v\mid p\), normalise \(|p|_v=p^{-1}\).
If \(|z|_v>1\), both factors \(f_j\) have absolute value
\(|z|_v^2\). Otherwise they are units for odd \(p\) by the
residue condition. At two each has absolute value at least
\(2^{-2}\). Indeed a smaller value would make \(z-j\)
a unit giving an approximate root to order greater than
twice the order of the derivative, contrary to the local
nonsquare condition.

At the complex place,
\[
            \max_{j=0,1}|f_j(z)|
                 \ \ge\ \frac1{400}\max(1,|z|)^2 .
\]
For \(|z|\ge20\) use \(|f_0(z)|\ge |z|^2-99\).
If both moduli were less than one, their difference
\(2z-1\) would have modulus less than two, implying
\(|z|<3/2\) and contradicting \(|f_0(z)|<1\).
This proves the other case. Choose the larger factor
at infinity. The product formula gives it mass at least
\(2h_0(z)-\log1600\), since the weights above two sum
to one and no other finite loss occurs. The other factor
has nonnegative mass by integrality outside \(S\). Thus
\[
                \mu_S(f(z))\ge4h_0(z)-2\log1600 .
\]
All these sums have finite support for each given tuple.

Take distinct primes \(q,c_1,c_2\) one modulo \(44\),
with \(q>4\cdot1600^{2m}\). All lie outside every allowed
\(S\), since \(11\) is a square in the corresponding rational
local fields by reciprocity. With \(M=q\prod_i f(z_i)\)
the required height bound follows. Use the certificate
\eqref{eq:circle71} as in Theorem~\ref{th:fields72}(i)
with \(d=1\) and \(w=\mathcal L=0\). The forward congruences
involve only finitely many primes for any individual tuple.
This proves the uniform assertion.

Except for finitely many primes, the condition means that
\(p\) splits in \(K\) and \((11/p)=-1\), since a rational
unit becomes a square in a quadratic residue field extension
at an odd prime. The two quadratic characters are independent
because \(K\) is imaginary and \(\Q(\sqrt{11})\) is real.
The prime number theorem in progressions gives the stated
density. For \(K=\Q(i)\), the two classes \(1,5\bmod8\)
each contribute \(1/8\) after imposing \((11/p)=-1\).
Indeed for either class \((11/p)=(p/11)\) and five of
the ten nonzero classes modulo eleven are nonsquares.
\end{proof}

\subsection{A restriction on prescribing the quotient}
\label{sec:quotient72}

In attempting to reuse a coordinate of the circle construction,
one might first make \(Y=MV\) a circle ordinate and then prescribe
\(V\) at primes of \(M\). The following obstruction persists
when the prescribed prime occurs to arbitrarily high order in
\(M\). It concerns this additional prescription alone.

\begin{proposition}\label{prop:quotient72}
For each \(b\ge1\) there is an effective prime \(r_b\notin\{2,3,5\}\)
such that, for \(M=3^b r_b\),
\[
 x^2+Y^2=1,\qquad Y=MV,\qquad x,Y,V\in\Z[1/5]
       \quad\Longrightarrow\quad V\in3\Z[1/5].
\]
This also holds with \(\mathcal O_K[1/5]\) in place of
\(\Z[1/5]\) for any totally real algebraic extension \(K\)
in which five has a unique prime in every finite layer.
\end{proposition}
\begin{proof}
For the extension assertion, Lemma~394.3 of~\cite{Full56} at
\(q=3\) already gives rational coordinates, since five is a
nonsquare modulo three. It suffices to work over \(\Z[1/5]\).
By unique factorisation in \(\Z[i]\), the norm-one elements are
\[
             x+iY=\eta\lambda^j,\qquad
 \eta\in\{1,-1,i,-i\},\quad j\in\Z,\quad
             \lambda=(3+4i)/5=(2+i)/(2-i).
\]
Write \(\lambda^m=T_m+iY_m\), with \(m=3^{b-1}\).
Let \(A=5^m T_m\). It is divisible by three, since
\(\lambda\) reduces to a purely imaginary unit modulo three
and \(m\) is odd. It is prime to five, since otherwise the
norm of \((2+i)^{2m}\) would force its other coordinate to be
divisible by five too, contrary to coprimality of \(2+i,2-i\).
Choose any prime \(r_b\) of the larger in absolute value of
\(2A\pm5^m\). These integers are odd and prime to three and
five, and the larger absolute value is at least \(5^m\).
Thus
\[
        Y_{3m}=Y_m(4T_m^2-1)\equiv0\bmod r_b,\qquad
                           Y_m\not\equiv0\bmod r_b.
\]
Indeed \(Y_m\equiv0\) would imply \(T_m^2\equiv1\), giving
\(4T_m^2-1\equiv3\). In the norm-one group of the quadratic
algebra modulo \(r_b\), divided by \(\{\pm1\}\), the class
of \(\lambda\) therefore has order \(3^b\). The class of
\(i\) has order two. Since \(r_b\mid Y\), the class of
\(\eta\lambda^j\) is trivial, so \(\eta=\pm1\) and \(3^b\mid j\).
The condition \(3\mid Y\) also gives \(2\mid j\).
For \(j\ne0\), the binomial calculation of
Section~394 of~\cite{Full56} at \(Y_2=24/25\) gives
\(v_3(Y)=1+v_3(j/2)\ge b+1\), as required. For \(j=0\)
one has \(Y=0\).
\end{proof}

The script \path{checks/check_fields72.py} checks examples of
the local choices and the quartic certificate, the contribution
from \(5\bmod8\) for \(\Q(i)\), and the first instances of
this obstruction.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}